\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.94in,top=1.02in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Sparse changes of denominator in reciprocal Mersenne sums},
 pdfsubject={Sharp bounds on the size and spacing of shifts in reciprocal Mersenne sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\I}{\mathcal I}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\begin{document}
\begin{center}
{\fontsize{16.5}{20}\selectfont\bfseries Sparse changes of denominator in reciprocal Mersenne sums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
In an infinite sum of reciprocals of distinct Mersenne numbers, allow
occasional changes of denominator from \(2^n-1\) to \(2^n-4\).
We prove that every sufficiently small positive real number, and also \(1/2\),
has such an expansion with \(O(\log X/\log\log X)\) changes through
exponent \(X\), even if a change at \(a\) forbids another before \(2a-2\).
We show that waiting until \(2a-1\) forces logarithmically many changes
for some arbitrarily small targets. For denominators \(2^n-b_n\) with
real shifts \(1\le b_n\le B\) and no spacing restriction, we prove that
a uniformly sublinear number of changes suffices for all sufficiently
small positive targets exactly when \(B>3\).
\end{abstract}

\section{How few denominators need to change?}\label{sec:intro}

Can we write \(1/2\) as an infinite sum of terms \(1/(2^n-1)\), using
each exponent at most once? Erd\H{o}s \cite[p.~105]{E} asked whether
\emph{every} such sum is irrational. This is problem~257 in Bloom's list
\cite{Bloom}. The question remains open even for the target \(1/2\).

For some other targets the obstacle is easy to see. The sum of
\emph{all} the terms after \(1/15\) satisfies
\[
 \sum_{j>4}\frac1{2^j-1}
 \le \frac{32}{31}\sum_{j>4}2^{-j}
 =\frac2{31}<\frac1{15}.
\]
A number just below \(1/15\) is too small to use any of the first four
terms and too large to make up from the rest. There are gaps like this
arbitrarily close to zero. We ask how often we need a second choice of
denominator to fill them all.

Write \(w_n=1/(2^n-1)\) and \(R_n=\sum_{j>n}w_j\). At each exponent we may
omit the term, take \(w_n\), or, for \(n\ge3\), take \(v_n=1/(2^n-4)\).
Call this last choice a \emph{change}. We require infinitely many terms.
Let \(M(X)\) count the changes through exponent \(X\). We include
\(1/2\) because \(1/2=w_2+w_3+1/42\). Since \(1/42<R_3\), we can
expand the remainder using only exponents from 4 onwards.

\begin{theorem}\label{main}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{basic} Every \(x\in(0,R_3]\cup\{1/2\}\) has an expansion in which
consecutive changes \(a<a'\) satisfy \(a'\ge2a\).
\item\label{lower} Even under the weaker rule \(a'\ge2a-1\), for each
integer \(s\ge5\) some \(x_s\in[2^{1-s},w_{s-1}]\) has a unique expansion.
Its changes occur precisely at \(s,2s,4s,\ldots\).
\item\label{upper} Every \(x\in(0,R_3]\cup\{1/2\}\) has an expansion with
\[
             a'\ge 2a-2 \qquad\text{and}\qquad
             M(X)=O\!\left(\frac{\log X}{\log\log X}\right)
             \quad(X\to\infty).
\]
The implied constant and the threshold for \(X\) are absolute.
\end{enumerate}
\end{theorem}

The \emph{doubling rule} in part~\ref{basic} gives
\(M(X)\le1+\lfloor\log_2 X\rfloor\) for \(X\ge1\).
For \(x_{10}\) the changes must occur at \(10,20,40,80,\ldots\)
even if we allow 19 after 10, 39 after 20, and so on.
Allowing 18 after 10 and, in general, \(2a-2\) after \(a\) makes
\(M(X)=o(\log X)\) possible for every target in part~\ref{basic}.
The optimal count under this rule remains open.

\subsection{Why subtract four?}

Erd\H{o}s also considered bounded shifts of the powers of two
\cite[p.~105]{E}. To see how large a shift we need, consider expansions
\begin{equation}\label{eq:reps}
 x=\sum_{n\in\mathcal A}\frac{1}{2^n-b_n},
 \qquad \mathcal A\subseteq\N=\{1,2,\ldots\}\text{ infinite},
 \qquad 1\le b_n<2^n .
\end{equation}
The \emph{shift} is \(b_n\). A term with \(b_n=1\) is \emph{ordinary}.
Every other selected term counts as a change.
A bound is \emph{uniform} if each target has one expansion satisfying
it for all cutoffs \(X\), with the same bound for every target.

\begin{theorem}\label{sizes}
Allow real shifts in \([1,B]\), where \(B\ge1\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{intshifts} Without a spacing restriction, some interval
\((0,\epsilon]\) admits a uniform bound \(M(X)=o(X)\) if and only if
\(B>3\). In that case the two shifts 1 and \(\min(B,4)\) suffice for
a uniform bound \(M(X)=O_B(\log X)\).
\item\label{realshifts} Under the doubling rule \(a'\ge2a\), the least \(B\)
that permits an expansion for every sufficiently small positive target
is \(11/3\). The two shifts 1 and \(11/3\) suffice.
\end{enumerate}
\end{theorem}

Shifts 1 and 3 alone already represent every target in \((0,1/8]\).
The issue at \(B=3\) is the cost. For arbitrarily large \(X\), some
target forces changes at a positive fraction of the first \(X\) exponents.
For integer shifts the smallest upper bound permitting a uniform
sublinear count is therefore 4.

\subsection{Earlier interval results}

Kova\v{c} and Tao \cite[\S5, p.~17]{KT} obtained an interval containing
\(3/4\) using every exponent and denominators \(2^n+b_n\) with
\(b_n\in\{1,\ldots,5\}\). For subtractions, Kova\v{c} \cite{K} used every
exponent from 100 onwards and allowed the six shifts \(1,\ldots,6\).
With omissions allowed, the interval criterion of Crmari\'c and
Kova\v{c} \cite[Lemma~4(a)]{CK} gives the interval for shifts 1 and 3.
In Section~\ref{sec:three} we use the same comparison to show why
a sublinear count is impossible at 3 and why any larger shift suffices.
The interval criterion allows independent choices at each position.
Under doubling one change rules out another for a long stretch.

\subsection{Why one position matters}

When the remainder falls in a gap, using shift 4 at the next exponent
\(a\) lets us take every ordinary term through \(2a-2\).
Sections~\ref{sec:gap}--\ref{sec:algorithm} prove this and explain
the constant \(11/3\). Section~\ref{sec:forcing} constructs targets
that force the entire block and then force us to skip \(2a-1\).
The first new opportunity to break the pattern is therefore the
last selected term, at \(2a-2\).

In Section~\ref{two} we use that term to construct two continuations
of the same sum. The aim is to get through a long stretch using
only a bounded number of changes.
If either continuation offers many places for another change,
we try them one at a time. Section~\ref{records} shows how to distinguish
nearby failures by recording a prime and a few binary digits.
Two trials with the same record would differ at a prime multiple
by more than their combined errors. Thus if there are more trials
than possible records, some trial succeeds.

What if there are very few places to choose from? Then the two continuations
consist mostly of long intervals, each entirely selected or entirely omitted.
We show that the selections agree except at a few positions. Yet at
a prime multiple deep inside a block of agreement we can still detect
the first change on which they differ. This contradicts equality of the sums.
We use Bertrand's postulate and the prime number theorem to find suitable primes.

Section~\ref{restore} returns to ordinary denominators. For a rational
target with infinitely many changes from shift 1 to shift 4, restoring
the original denominators gives an irrational sum under \(a'\ge2a-2\).
If \(M(X)=o(\log X)\), it gives a Liouville number even without spacing.

\section{How much of the gap can one change cover?}\label{sec:gap}

By Kakeya's criterion \cite[p.~251]{Kakeya}, the subsums of a convergent
decreasing positive series fill an interval exactly when each term is
at most the sum of all later terms. Here \(w_n>R_n\) for every \(n\)
\cite[Remark~4.1]{KT}. We need the size of the difference.
With \(z=2^{-n}\), expanding the fractions and summing the resulting
geometric series gives
\begin{equation}\label{eq:tail}
 w_n=\sum_{k\ge1}z^k,\qquad
 R_n=\sum_{k\ge1}\frac{z^k}{2^k-1},\qquad
 w_n-R_n=\frac23z^2+O(z^3).
\end{equation}
The rearrangement is valid by positivity. The ordinary choices cannot
reach the open interval \((R_n,w_n)\). We will use both bounds
\begin{equation}\label{eq:bounds}
 T_n:=z+\frac{z^2}{3}<R_n
 \le T_n+\frac{z^3}{7(1-z)}.
\end{equation}
In particular, the rational threshold \(T_n\) captures the tail to
second order.

Changing the shift at \(j\) from 1 to \(b\) adds
\begin{equation}\label{eq:gain}
 \delta_j(b)=\frac{1}{2^j-b}-w_j
 =\frac{(b-1)4^{-j}}{(1-b2^{-j})(1-2^{-j})}.
\end{equation}
For a target just below \(w_n\), even a changed term at \(n\) is too
large. At the first available position \(n+1\), the gain is
\((b-1)z^2/4+O_b(z^3)\). Comparing this with \eqref{eq:tail} suggests
the boundary \((b-1)/4=2/3\), or \(b=11/3\).

\begin{proposition}\label{prop:necessary}
If \(1\le B<11/3\), then for every sufficiently large \(n\) the rational
number \(\xi_n=w_n-8^{-n}\) has no representation with shifts in
\([1,B]\) satisfying the doubling rule.
\end{proposition}

\begin{proof}
Since \(\xi_n<w_n\), all selected exponents exceed \(n\). The first change, if any, gains
at most \(\delta_{n+1}(B)\) by monotonicity in \eqref{eq:gain}. Every further change has index at least \(2n+2\).
Even including every ordinary term, we obtain at most
\[
 R_n+\delta_{n+1}(B)+\sum_{j\ge2n+2}\delta_j(B)
 =z+\left(\frac13+\frac{B-1}{4}\right)z^2+O_B(z^3).
\]
The last sum is \(O_B(z^4)\). The bound falls short of \(\xi_n=z+z^2+O(z^4)\)
since \(\frac13+\frac{B-1}4<1\).
\end{proof}

\section{An expansion that leaves room for doubling}\label{sec:algorithm}

Fix one alternative shift \(b\) with \(11/3\le b\le4\), and put
\(v_j(b)=1/(2^j-b)\), so that \(v_j(4)=v_j\). We use the idea of keeping the remainder in an
interval of available tail sums, as in Kova\v{c} and Tao
\cite[Lemma~5.1]{KT}. The extra requirement here is to ensure a long
run of ordinary choices immediately after a change.

For example, take \(x=1/15\) and \(b=4\). Using \(w_4\) would finish
in one step, whereas we want infinitely many terms. Skip 4 and take
the larger choice at 5. The remainder is
\[
 \frac1{15}-\frac1{28}=\frac{13}{420}.
\]
This is just below \(2^{-5}\), the sum of the dyadic weights after 5.
We can take \(1/63,1/127,1/255\) in succession, leaving
\(8933/2720340>1/511\). Taking \(1/511\) as well brings us to 10,
where the doubling rule first allows another change.

\paragraph{The rule.}
For \(0<x\le R_3\), start at \(n=4\) with remainder \(r=x\). For the target
\(1/2\) take \(w_2,w_3\) first, leaving \(1/2-1/3-1/7=1/42\).
We keep \(0<r\le R_{n-1}\) just before position \(n\). If \(r\le R_n\)
we may skip \(n\). If \(r>w_n\) we take \(w_n\). In the gap between
these cases we skip \(n\) and change the term at \(n+1\).

There is also a version using only rational comparisons when the target
and \(b\) are rational. It replaces each \(R_n\) by the slightly smaller
\(T_n\) in \eqref{eq:bounds}. This still covers \((0,1/8]\) since
\(T_3>1/8\). In the table use \(U_n=R_n\) throughout, or \(U_n=T_n\)
throughout if the starting remainder is at most \(T_3\).

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Current remainder & Action & Next index\\
\midrule
\(0<r\le U_n\) & Omit \(n\) & \(n+1\)\\
\(w_n<r\le U_{n-1}\) & Subtract \(w_n\) & \(n+1\)\\
\(U_n<r\le w_n\) & Omit \(n\), subtract \(v_{n+1}(b)\) & \(n+2\)\\
\bottomrule
\end{tabular}
\end{center}
The last row includes equality at \(w_n\) so that the expansion never ends.

\begin{lemma}\label{lem:residual}
The rule maintains \(0<r\le U_{n-1}\) at each new index \(n\).
\end{lemma}
\begin{proof}
The first row is immediate. The second uses \(U_{n-1}\le w_n+U_n\).
For \(R_n\) this is equality. For \(T_n\) the coefficients of \(z\)
and \(z^2\) agree on both sides and all later powers on the right
are positive, with \(z=2^{-n}\).
For the last row, \(v_{n+1}(b)\le z/(2(1-2z))<z<U_n\).
Thus the new remainder is positive.

For its upper bound it suffices to take the smallest \(b=11/3\).
At this endpoint the second-order comparison is an equality, so we
check the sign of every later coefficient.
\[
 r-v_{n+1}(b)
 \le w_n-v_{n+1}(11/3)
 =\frac z2+\frac{z^2}{12}
   +\sum_{k\ge3}\left(1-\frac{(11/3)^{k-1}}{2^k}\right)z^k
 <T_{n+1}\le U_{n+1}.
\]
The quantity subtracted from 1 is \(121/72>1\) at \(k=3\) and grows by
a factor \(11/6\) at each step.
\end{proof}

\begin{lemma}\label{lem:separation}
After a change at \(s=n+1\), the rule selects all the ordinary
terms at \(s+1,\ldots,2s-2\). The next change can occur no earlier
than \(2s\).
\end{lemma}
\begin{proof}
We measure how little is missing from the full ordinary tail.
If \(r\) is the remainder just before the last row of the rule,
the shortfall after taking \(v_s(b)\) is
\[
 D=R_s-(r-v_s(b))=R_n-r+\delta_s(b).
\]
By Lemma~\ref{lem:residual} and \eqref{eq:bounds} this is positive.
Since \(r>U_n\ge T_n\), \eqref{eq:bounds} and \eqref{eq:gain} give
\begin{equation}\label{eq:deficit}
 D<z^2\left(\frac{z}{7(1-z)}
          +\frac{3}{4(1-2z)(1-z/2)}\right)<z^2.
\end{equation}
Both terms in parentheses increase with \(z\), and their sum is less
than 1 at \(z=1/16\).

Subtracting an ordinary term leaves the shortfall unchanged.
Thus as long as we keep taking ordinary terms, the remainder before
position \(j\) is \(w_j+R_j-D\). For \(s<j\le 2n\) we have
\(R_j>2^{-j}\ge z^2>D\). The second row therefore applies throughout
this range by induction. The first position where the last row can
apply again is \(2n+1\), and that row changes the \emph{next} term,
at \(2n+2=2s\).
\end{proof}

The remainder is positive at every finite step and tends to zero by
Lemma~\ref{lem:residual}. The expansion is therefore infinite.
Lemma~\ref{lem:separation} gives the doubling rule. Taking \(b=4\)
and \(U_n=R_n\) proves Theorem~\ref{main}\ref{basic}. Taking \(b=11/3\)
and applying Proposition~\ref{prop:necessary} proves
Theorem~\ref{sizes}\ref{realshifts}.

\section{What happens without a spacing restriction?}\label{sec:three}

To see why the threshold drops from \(11/3\) to 3, we first ask
what shift 3 can achieve if we use it as often as we like. Write \(u_j=1/(2^j-3)\) for \(j\ge4\).
For \(n\ge3\) put \(z=2^{-n}\). The maximum available sum past \(n\) is
\begin{equation}\label{eq:M}
 L_n=\sum_{j>n}u_j
 =\sum_{k\ge1}\frac{3^{k-1}z^k}{2^k-1}
 =z+z^2+\frac97z^3+O(z^4).
\end{equation}

\paragraph{Coverage.}
For \(n\ge4\), the largest gap among \(0,w_n,u_n\) is \(w_n\),
since \(u_n-w_n<z\). Comparing coefficients in \eqref{eq:M} gives
\(L_n>w_n\). The coefficients agree at \(k=1,2\), and
\(3^{k-1}>2^k-1\) for \(k\ge3\). Hence the three translates of
\((0,L_n]\) by \(0,w_n,u_n\) cover \((0,L_{n-1}]\).
This is the argument of Crmari\'c and Kova\v{c}
\cite[Lemma~4(a)]{CK}, with the left endpoint omitted to ensure
infinite support. Starting at 4 with \(0<x\le L_3\), we keep the
remainder in \((0,L_n]\) at step \(n\). Since \(L_n\to0\) and
\(L_3>1/8\), this gives the required interval.
With shifts at most 2 the largest sum after \(n\) is
\(z+(2/3)z^2+O(z^3)\), too small to reach \(\xi_n=w_n-8^{-n}\)
for large \(n\).

\paragraph{Why 3 is too small for sparse changes.}
For the targets \(\xi_n=w_n-8^{-n}\) of Proposition~\ref{prop:necessary},
the largest possible tail has little to spare. By \eqref{eq:M},
\[
 L_n-\xi_n=\tfrac97 z^3+O(z^4)<2z^3
\]
for all sufficiently large \(n\). No exponent up to \(n\) can occur.
Even with arbitrary real shifts in \([1,3]\), omitting a position \(j>n\)
or taking the ordinary term there loses at least
\[
 u_j-w_j=\frac{2}{(2^j-3)(2^j-1)}>2\cdot4^{-j}
\]
from the maximum. For \(n<j\le X_n:=\lfloor 3n/2\rfloor-1\) this exceeds
the entire surplus. Every one of these positions must therefore be
changed. For integer shifts each must use 3, since even
\(u_j-1/(2^j-2)>4^{-j}>2z^3\) there.

Thus \(M(X_n)\ge X_n-n=X_n/3+O(1)\). The target varies with \(n\),
but \(\xi_n\to0\), ruling out a uniform sublinear bound on every
interval \((0,\epsilon]\).

\paragraph{Why any larger shift works.}
A single change at \(n+1\) may gain too little to cover the gap
\(w_n-R_n\). Without a spacing rule we can pool the gains of several
consecutive changes. Take \(b=\min(B,4)>3\) and fix a block length
\(k\ge1\). By \eqref{eq:gain} the total gain is
\[
 G_n=\sum_{j=1}^k\delta_{n+j}(b)
     =c_k4^{-n}+O_{b,k}(8^{-n}),\qquad
 c_k=(b-1)\sum_{j=1}^k4^{-j}=\frac{b-1}{3}(1-4^{-k}).
\]
For example, at \(b=7/2\) one change gives \(c_1=5/8\), short of the
gap coefficient \(2/3\), but two give \(c_2=25/32\).
In general \(c_k\) increases to \((b-1)/3>2/3\) and is strictly less
than 1 for every finite \(k\). Fix \(k\) with \(c_k>2/3\).
By \eqref{eq:tail} we can choose \(n_0\ge\max(4,k)\) so that
\[
                     w_n-R_n<G_n<4^{-n}\qquad(n\ge n_0).
\]

Start at \(n_0\) with any target in \((0,R_{n_0-1}]\). Use the ordinary
decisions of Section~\ref{sec:algorithm} with \(U_n=R_n\) until the
remainder \(r\) satisfies \(R_n<r\le w_n\). Omit \(n\) and use shift \(b\)
at all positions from \(n+1\) through \(n+k\). The new remainder is
\(R_{n+k}-D\), where
\[
                  D=G_n-(r-R_n),\qquad 0<D<4^{-n}.
\]
As in Lemma~\ref{lem:separation}, this shortfall stays fixed while we
take ordinary terms. Since \(n+k\le2n\) and \(R_j>2^{-j}\ge4^{-n}\)
for \(n+k\le j\le2n\), the remainder stays positive all the way
through \(2n\). Resume at \(2n+1\).

Successive gaps requiring intervention thus occur at indices more
than twice as large as their predecessors. Each costs only \(k\)
changes, so \(M(X)=O_B(\log X)\) uniformly. The positive remainders
tend to zero, giving an infinite expansion and completing the proof
of Theorem~\ref{sizes}\ref{intshifts}.

\section{When exact doubling is forced}\label{sec:forcing}

We now work backwards. To force a change at \(s\), choose a target
larger than anything obtainable with the ordinary term at \(s\), yet
smaller than the preceding term. To force another change at \(2s\),
we need a prescribed remainder there. Lemma~\ref{lem:separation}
suggests taking the whole ordinary block through \(2s-2\). Skipping
\(2s-1\) then puts us in a position to repeat the construction.

From here on we use only shifts 1 and 4 and write
\(\delta_j=\delta_j(4)=v_j-w_j\). For \(s\ge5\), define
\[
 \I_s=[2^{1-s},w_{s-1}],\qquad
 B_s(y)=v_s+\sum_{j=s+1}^{2s-2} w_j+y .
\]
For example, \(B_6(y)\) starts with \(1/60\) and the four ordinary
terms at \(7,8,9,10\). If the remainder \(y\) lies in
\(\I_{12}=[1/2048,1/2047]\), then \(1/2047\) at 11 would use up
at least the whole remainder. An infinite expansion must skip 11,
leaving the choice at 12 available. We have to show that every admissible
representation of \(B_6(y)\) reaches 11 with exactly this remainder.

\begin{lemma}\label{lem:force}
If \(s\ge5\) and \(y\in\I_{2s}\), then \(B_s(y)\in\I_s\).
Every representation of \(B_s(y)\) with shifts in \(\{1,4\}\)
satisfying \(a'\ge2a-1\) at consecutive changes starts with the displayed terms of \(B_s\),
omits \(2s-1\), and leaves exactly \(y\) from position \(2s\) onwards.
\end{lemma}

\begin{proof}
Put \(t=2^{-s}\le1/32\), so \(2t^2\le y\le w_{2s-1}\).
We first prove
\begin{equation}\label{eq:pin}
 w_s+\sum_{j>s}v_j < B_s(y)< w_{s-1}.
\end{equation}
For the left inequality, the advantage of changing \(s\) must pay
for every later change a competing representation could make, and
for replacing the ordinary tail after \(2s-2\) by \(y\).
The difference between the middle and left sides is exactly
\[
 \delta_s-\sum_{j>s}\delta_j-(R_{2s-2}-y).
\]
The first two terms together contribute \(2t^2\) to leading order,
and \(R_{2s-2}-y\) can cost us that much. We therefore keep the cubic
term. Put \(f(u)=1/((1-u)(1-4u))\). By \eqref{eq:gain},
\(\delta_s=3t^2 f(t)\), while monotonicity of \(f\) gives
\[
 \sum_{j>s}\delta_j\le f(t)\sum_{j>s}3\cdot4^{-j}=t^2 f(t).
\]
Thus the net gain is at least \(2t^2f(t)>2t^2+10t^3\).
On the other hand, \eqref{eq:tail} implies
\[
 2^{-m}<R_m\le 2^{-m}+\frac{4^{-m}}{3(1-2^{-m})}.
\]
With \(m=2s-2\) this gives
\(R_{2s-2}-y<2t^2+6t^4\), proving the strict lower bound.

For the right inequality in \eqref{eq:pin}, observe that
\(R_{2s-2}-y\ge R_{2s-1}>2t^2\). Also
\(R_{s-1}<2t+2t^2\) and \(\delta_s<4t^2\). Consequently
\[
 B_s(y)=R_{s-1}+\delta_s-(R_{2s-2}-y)<2t+4t^2<w_{s-1}.
\]
The left side of \eqref{eq:pin} exceeds \(2t\). This proves membership
in \(\I_s\).

The upper bound in \eqref{eq:pin} excludes all exponents below \(s\), and the lower
bound forces \(v_s\) even if all later shifts were free. The next change is
forbidden through \(2s-2\), so every term selected from \(s+1\)
through \(2s-2\) is ordinary.
Omitting even one of \(w_{s+1},\ldots,w_{2s-2}\) would leave more
than \(4t^2+y\ge6t^2\) to supply from \(2s-1\) onwards. But even
with shift 4 everywhere, those positions can supply at most
\[
 \sum_{j\ge2s-1}v_j
 \le \frac{1}{1-8t^2}\sum_{j\ge2s-1}2^{-j}
 =\frac{4t^2}{1-8t^2}<5t^2.
\]
The whole ordinary block is forced. Since \(y\le w_{2s-1}<v_{2s-1}\), taking
the next term in either form would leave no positive remainder. This excludes it
even at the upper endpoint, since the representation must be infinite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\ref{lower}]
To force two changes, let the remainder after the first block
range over \(B_{2s}(\I_{4s})\). It lies in \(\I_{2s}\), so the first
block is forced, and its removal leaves the second block forced as well.
For \(k\ge1\) put
\[
 J_k=(B_s\circ B_{2s}\circ\cdots\circ B_{2^{k-1}s})(\I_{2^k s}).
\]
By Lemma~\ref{lem:force} these are nested closed intervals in
\(\I_s\subset(0,1/8]\). Indeed the extra innermost map in \(J_{k+1}\)
carries \(\I_{2^{k+1}s}\) into \(\I_{2^ks}\). Each \(B_j\) is a
translation, so with \(m=2^ks-1\) the length of \(J_k\) is
\[
 |\I_{2^ks}|=w_m-2^{-m}=\frac{1}{2^m(2^m-1)}>0.
\]
Both endpoints are rational. Section~\ref{sec:algorithm} supplies a
representation for every target in \(J_k\). Removing the forced prefix
from any expansion satisfying \(a'\ge2a-1\) leaves a tail satisfying the same rule.
We may therefore apply the lemma repeatedly. This fixes every choice through \(2^ks-1\),
including the omissions.

The lengths tend to zero. Hence there is a unique point in all the
\(J_k\), and for that target every position is fixed. Its unique
representation has a change at \(2^is\) for every \(i\ge0\) and nowhere else.
\end{proof}

Thus for one fixed real target the number of changes through \(X\ge s\)
is exactly \(1+\lfloor\log_2(X/s)\rfloor\). We have no rationality
conclusion for that target. For any prescribed finite run we can use
the rational left endpoint of \(J_k\). For instance, taking \(s=6\)
and \(k=7\) starts the construction with \(2^{-767}\) and forces
changes at \(6,12,24,48,96,192,384\).

The locations must be allowed to depend on the target. Even without
any spacing restriction, \eqref{eq:pin} forces a change at \(s\) for every
target in \(J_1\) when the only shifts are 1 and 4. Thus any fixed set
of permitted locations that works for all sufficiently small positive
targets must contain every sufficiently large exponent.

\section{Two ways past an ordinary failure}\label{two}

The forced block ends with \(w_{2s-2}\), followed by an omission at
\(2s-1\). This explains why permitting a change at \(2s-1\) did not help.
From now on we allow the next change at \(2s-2\) and prove
Theorem~\ref{main}\ref{upper}. At the end of each block we have a second
choice. We must make it useful without exhausting the remainder.

\subsection{The standard block}

Use the exact tail \(U_n=R_n\) in Section~\ref{sec:algorithm}.
We call the last row of the table a \emph{failure at \(n\)} because
neither ordinary decision works. The amount \(u\) left at this point
satisfies \(R_n<u\le w_n\). By \eqref{eq:tail} the gap has length
\begin{equation}\label{gap}
 \Delta_n=w_n-R_n=\sum_{h\ge2}
 \left(1-\frac1{2^h-1}\right)2^{-hn},
 \qquad \frac23<4^n\Delta_n<\frac23+\frac{2^{-n}}{1-2^{-n}}.
\end{equation}
At a failure set \(s=n+1\) and \(N=2n=2s-2\). By
Lemma~\ref{lem:separation} the rule omits \(n\) and takes the
\emph{standard block}
\[
                v_s,\ w_{s+1},\ \ldots,\ w_N .
\]
The shortfall calculated in Lemma~\ref{lem:separation} tells us how
much room is left at \(N\). The remainder \(r\) satisfies
\begin{equation}\label{room}
  R_N-r=\delta_s-(u-R_n),\qquad
                \tfrac1{10}2^{-N}<r<R_N .
\end{equation}
Indeed, \eqref{eq:gain} and \eqref{gap} give
\(4^n\Delta_n<3/4<4^n\delta_s<9/10\) for \(n\ge4\), and
\(R_N>2^{-N}=4^{-n}\).
Repeating these steps defines continuation \(A\). Call the index of the changed term in a standard block its
\emph{start}. The next failure is at least \(N+1\), so the next start is at least \(2s\).

\subsection{A second choice of exponent}

Changing \(w_N\) to \(v_N\) costs far less than the available remainder.
The risk is that we meet a new gap before another change is allowed.
If that happens, the gap itself tells us where to put the change instead.

\begin{lemma}\label{backup}
For all sufficiently large \(N\) there is a second continuation \(B\).
It first differs from \(A\) by changing a selected \(w_j\) to \(v_j\),
where \(N\le j\le2N-4\). It can then make ordinary decisions through
\(2j-4\). Thereafter it follows the standard procedure, with its next
standard start at least \(2j-2\).
\end{lemma}

\begin{proof}
Try \(j=N\). By \eqref{room}, \(0<r-\delta_N<R_N\).
If ordinary decisions succeed through \(2N-4\), we are done.
Otherwise let \(t\) be the first failure, with \(N<t\le2N-4\).
Include \(t\) in the selected prefix to form the upper endpoint of that gap. Thus
\[
 r-\delta_N=\sum_{i\in D}w_i-d,\qquad
 t\in D\subseteq[N+1,t],\qquad 0\le d<\Delta_t .
\]
With \(w_N\) unchanged, the same selection \(D\) leaves
\(\delta_N-d\in(0,R_t)\), since \(\delta_N<4\cdot4^{-N}\) for large
\(N\) and \(2^{-t}\ge16\cdot4^{-N}\).
Consequently \(A\) selects exactly \(D\) on these positions.
Indeed, read an ordinary prefix backwards from a remainder in \((0,R_t]\).
At a selected position \(i\) the previous remainder exceeds \(w_i\),
and at an omission it is at most \(R_i\).

Keep \(w_N\) and change \(w_t\) instead. The new remainder is
\[
 V=\delta_N-d-\delta_t,\qquad 0<V<4\cdot4^{-N}<R_t,
\]
since \(d+\delta_t<5\cdot4^{-t}\) and \(t\ge N+1\).

Why does a calculation modulo 16 help here? If a second failure
occurs by \(2t-4\), replacing each term of its upper endpoint by
\(2^{-i}\) puts that endpoint on a grid of mesh
\(2^{-(2t-4)}=16\cdot4^{-t}\). The change at \(t\) costs about
\(3\cdot4^{-t}\). We will see that, in units of \(4^{-t}\), the
first gain \(\delta_N\) cannot come close enough to 3 modulo 16.

Suppose ordinary decisions now fail at \(z\le2t-4\).
No position below \(2N-1\) can occur even in the upper endpoint of
this gap, since \(V<2^{-(2N-2)}\) and \(R_i>2^{-i}\).
Replace the terms of that endpoint by their first powers \(2^{-i}\).
The resulting number \(P\) satisfies
\[
 4^t P\in16\Z,\qquad |V-P|<6\cdot 2^{-4N}.
\]
For the error bound, the endpoint exceeds \(V\) by less than \(4^{-z}\), and exceeds
\(P\) by at most \(\sum_{i\ge2N-1}4^{-i}/(1-2^{-i})<6\cdot2^{-4N}\).
Both errors have the same sign.

At this scale the first two terms of \(\delta_N\) suffice. Write
\[
 4^t\delta_N=A_0+E,\qquad
 A_0=3\cdot2^{2t-2N}+15\cdot2^{2t-3N},\qquad
 0<E<64\cdot2^{2t-4N}\le\tfrac14 .
\]
After extracting \(2^{2t-4N}\), the remaining series starts at 63
and its later terms sum to at most \(256\cdot2^{-N}/(1-4\cdot2^{-N})\).
Now
\[
 A_0-4^t P=4^t\delta_t+4^t d-E+4^t(V-P).
\]
For large \(N\), \eqref{eq:gain} and \eqref{gap} give
\(3<4^t\delta_t<3.001\) and \(0\le4^t d<0.67\).
The last error has magnitude below \(6/256\). Thus the residue of
\(A_0\) in \([0,16)\) would have to lie in \((2.72,3.70)\).

When \(t=N+1\) that residue is \(12+o(1)\).
Otherwise the first term of \(A_0\) is divisible by 16. The residue of
the second, a power of two times 15, is at most \(15/8\) or belongs to
\[
                  \{15/4,\ 15/2,\ 15,\ 14,\ 12,\ 8\}.
\]
Even \(15/4\) is too large. This contradiction proves the lemma.
\end{proof}

We count the change at \(j\) in \(B\) separately from the
standard starts. When \(j=N\) it replaces the last ordinary term of the
initial block. In either case the first possible failure after this
change is at \(2j-3\), exactly late enough to permit the next standard block.

\section{Advancing by a growing factor}\label{advance}

For the rest of the upper bound let \(N=2n\) arise from a failure at \(n\),
and put \(K=\lfloor\sqrt{\log N}\rfloor\).
A prefix is \emph{ready} at \(m\) if its remainder lies in \((0,R_m]\)
and a failure at \(m+1\) could legally start a standard block at \(m+2\).
The next lemma is the main step.

\begin{lemma}\label{advancelemma}
Starting at a failure with the change at \(n+1\) allowed, we can reach
a ready prefix at some \(m\ge KN\) using at most an absolute number of
changes, for all sufficiently large \(N\).
\end{lemma}

Here is how the lemma saves a factor of \(\log\log X\). Doubling alone
allows \(O(\log K)\) changes before we reach \(KN\). With a bounded cost
for the whole stage, the next failure index \(n'\), if it exists, satisfies
\[
 n'>2n\lfloor\sqrt{\log(2n)}\rfloor,
 \qquad \log n'-\log n\ge\tfrac12\log\log n-O(1).
\]
We pay a bounded number of changes for this entire gain in \(\log n\).
Section~\ref{lastprime} sums these gains. We keep \(K\) small enough that
both the number \(2^{O(K)}\) of possible binary records in
Section~\ref{records} and the factorial \((5K+2)!\) used to align digits
in Section~\ref{few} grow more slowly than every positive power of \(N\).

Fix a large absolute integer \(R\), chosen in Section~\ref{lastprime}.
Consider the continuations \(A,B\) of Section~\ref{two}.
If either has fewer than \(R\) further standard starts through \(KN\),
follow it through \(KN\) and finish any block in progress.
A failure exactly at \(KN\) starts a block at \(KN+1\). Finish that
block too. Even counting this last change, the initial change and
the possible extra change in \(B\), the cost is at most
\((R-1)+1+1+1=R+2\). The prefix is ready since \(KN>4N\) for large \(N\),
so the wait after the extra change is over.

Otherwise let \(T\) be the earlier of the two \(R\)-th further standard
starts. The first further start is at least \(N+2\) in \(A\) and \(2j-2\)
in \(B\). Thus
\begin{equation}\label{range}
                2^{R-1}N\le T\le KN .
\end{equation}
Each continuation has at most \(R+3\) further standard starts through
\(5T\). One selects every position from \(T\) through \(2T-2\), by the
definition of a standard block.
We will compare them inside this full block.

A selected ordinary term at \(i\ge N\) is \emph{eligible} if \(i\ge2a-2\)
for the preceding change \(a\). This includes the last ordinary term
of a standard block. At each eligible \(i\le5T\) try keeping the prefix
before \(i\), using \(v_i\), then making only ordinary decisions through
\(20KN\). Require a positive remainder at the switch. The old remainder after \(i\) was at most \(R_i\), even at a block
end by \eqref{room}, and the switch only decreases it.
Success gives a ready prefix, since \(2i\le10KN\). The prefix and switch
together cost at most \(R+6\) changes.

We suppose from now on that every trial fails. Section~\ref{records}
bounds the number of eligible terms. Sections~\ref{few}--\ref{lastprime}
then show that the two continuations cannot represent the same number.
Throughout, a bound \(N^{o(1)}\) means at most \(N^\epsilon\) for every
fixed \(\epsilon>0\) and sufficiently large \(N\), uniformly in the target
and in all choices above.

\section{How many choices can fail?}\label{records}

\begin{lemma}\label{choices}
If every trial of Section~\ref{advance} fails, each continuation has
at most \(N^{o(1)}\) eligible terms in \([N,5T]\).
\end{lemma}

\begin{proof}
Split each continuation at its changes. Within one intervening stretch
the earlier changes are fixed. We will encode each unsuccessful choice
of \(i\) in that stretch by \(O(K)\) bits.

\subsection*{Restricting the possible positions}

Put \(C=20K\). Divide \([N,5T]\) into \(O(K^2)\) integer intervals
\([J,J+L]\) with \(L\le J/(100C)\), for example by using
\(\lfloor N/(100C)\rfloor\) consecutive positions at a time.
Keep to one stretch, one interval and one residue class modulo 3.
This keeps trial positions at least three apart.

Only the last candidate can lack enough remainder to pay \(\delta_i\).
Indeed, any later candidate contributes at least \(2^{-(J+L)}>\delta_i\)
to the old remainder after \(i\).

For each remaining trial let \(t_i\) be its first failure after the switch.
Write \(E_i\) for all the selected positions up to that failure,
including the failure position itself. Subtract the increments \(\delta_a\)
of the fixed earlier changes from the target, calling the result \(U\).
The upper endpoint of the gap then gives
\begin{equation}\label{endpt}
         0\le\sum_{d\in E_i} w_d+\delta_i-U<4^{-t_i},
                 \qquad i<t_i\le20KN\le CJ .
\end{equation}

At most one trial can fail at \(t_i\le8J/5\). Two distinct ordinary
sums through \(q=\lfloor8J/5\rfloor\) differ by at least \(2^{-q}\).
Indeed the first different term \(w_d\) outweighs all later ones through
\(q\) by \(\Delta_d+R_q\). But \eqref{endpt} puts the ordinary sums of
two such trials within \(O(4^{-J})\). If the sums coincide, then for
\(i<k\) the difference \(\delta_i-\delta_k>2\cdot4^{-i}\)
exceeds the combined errors in \eqref{endpt}, again impossible.

\subsection*{What to record for a later failure}

The increment \(\delta_i\) contributes at \(2i,3i,4i,\ldots\) when
we expand it in powers of \(1/2\). At a multiple beyond \(t_i\)
there are no new selected digits, yet before \(2t_i\) the endpoint
error is still small. We choose a \emph{prime} multiplier \(p\) in
this range and record one digit for each multiplier from 2 through \(p\).
If two trials have the same record, we can follow the carries in
their difference to rule out interference from smaller multipliers.

For \(t_i>8J/5\), choose a prime \(p\le2C\) with
\begin{equation}\label{pmargin}
             t_i+J/4\le pJ\le2t_i-J/4 .
\end{equation}
Write \(t_i/J=m+\theta\), with \(m\) integral and \(0\le\theta<1\).
If \(\theta\le3/4\), take \(m<p<2m\) by Bertrand's postulate
\cite[p.~194]{Bertrand}, or take 2 when \(m=1\).
Otherwise take \(m+1<p<2m+2\). Integrality gives both margins.

Around each multiple \(rJ\) set aside a short interval \([a_r,b_r]\), where
\[
 H=16C,\qquad B_0=4H,\qquad
 a_r=rJ-(r-1)H,\qquad b_r=r(J+L).
\]
We want two trials with the same record to agree in the gaps between
these intervals.

To see why, take \(p=5\). At positions near \(5i\), a contribution
with multiplier 2, 3 or 4 would come from near \(5J/2,5J/3\) or
\(5J/4\), respectively. All three locations lie in gaps.
A multiplier greater than 5 reaches below \(J\), where the trials
already agree. The first powers have ended by \eqref{pmargin}.
So agreement in the gaps leaves only multiplier 5. At \(5i\) the
change contributes \(4^4-1=255\), an odd coefficient that we can
detect as a half-integer after rescaling. At \(6i\), a contribution
with multiplier 2 could come from \(3i\), inside
the third interval. This is why we choose a prime.

Record \(p\) and the digit \(\ind_{E_i}(a_r-1)\) for each \(2\le r\le p\),
taking absent digits as zero. The margin \((r-1)H\) on the left ensures
that a proper multiple of an earlier interval leaves at least \(H\)
additional positions free, as we verify below.

\subsection*{Equal records force agreement in the gaps}

Suppose \(i<k\) have the same record. Set
\[
 G=\ind_{E_i}-\ind_{E_k},\qquad
 S=\delta_i-\delta_k+\sum_d G(d)w_d .
\]
The prefixes agree in selection through \(i\), including \(i\) itself.
By \eqref{pmargin}, \(G\) vanishes beyond \(pJ-J/4\). Expanding the
reciprocals gives
\begin{equation}\label{trialseries}
 S=\sum_{m\ge1} F_*(m)2^{-m},\qquad
 F_*(m)=\sum_{d\mid m}G(d)+\sum_{h\ge2}(4^{h-1}-1)
                 (\ind_{m=hi}-\ind_{m=hk}).
\end{equation}
Here \(\ind_{m=hi}\) denotes the indicator of the equality. The coefficient
\(4^{h-1}-1\) comes from subtracting the series for \(w_i\) from
\(v_i=\sum_{h\ge1}4^{h-1}2^{-hi}\).
Every contributing multiplier is at most \(m/J\), so summing the
geometric majorant gives \(|F_*(m)|\le3\cdot4^{m/J}\).

Read the series from the left, doubling the partial sum at each step.
The integer carry
\[
 c_y=\sum_{m\le y}2^{y-m}F_*(m)=2c_{y-1}+F_*(y),\qquad c_0=0,
\]
cannot grow very large. Indeed \(|S|<2^{-2\min(t_i,t_k)}\) by
\eqref{endpt}. For \(y\le pJ+J/8\), \eqref{pmargin} gives
\begin{equation}\label{carry}
 |c_y|\le 2^y|S|+\sum_{v\ge1}2^{-v}|F_*(y+v)|
 \le 2^{-J/8}+\frac{3\cdot4^{y/J}}{2^{1-2/J}-1}<2^{4C+4}.
\end{equation}
This bound holds for every allowed \(p\), even as \(C\) grows with \(N\).

We prove in order that \(G(m)=0\) for \(b_{r-1}<m<a_r\),
\(2\le r\le p\). Consider the slightly longer interval
\[
                         b_{r-1}<m<a_r+H .
\]
It contains no multiple of \(i\) or \(k\) with multiplier at least two,
since \(a_r+H\le rJ\). Every proper divisor \(d\) of \(m\) is at most
\(b_{r-1}\). By induction, one with \(G(d)\ne0\) would belong to
some \([a_\ell,b_\ell]\) with \(\ell<r\). Write \(m=ud\), \(u\ge2\).
If \(u\ell<r\), then \(m\le b_{r-1}\). Otherwise
\[
                m\ge u a_\ell=a_{u\ell}+(u-1)H\ge a_r+H .
\]
Both are impossible. Thus \(F_*=G\) throughout the longer interval.

Digits of magnitude at most one cannot bring a nonzero integer carry
back to zero. A carry of 1 could, however, persist through an arbitrarily
long string of digits \(-1\). This is why we recorded a digit.
At \(a_r-1\) the difference is zero, so any nonzero carry from \(b_{r-1}\)
through \(a_r-2\) would have magnitude at least two there. After \(H\)
more steps its magnitude would be at least \(1+2^H\), contradicting
\eqref{carry}. Hence all those carries vanish, and so do the intervening
digits and the recorded difference. This proves the induction.

\subsection*{Reading the choice at the prime multiple}

Inspect \(pi\le m\le pi+B_0\). Throughout this interval \(G(m)=0\).
Every proper divisor is below \(a_p\). For a divisor \(d\) in
\([a_\ell,b_\ell]\), \(\ell<p\), with \(m=ud\), we must have \(u\ell=p\).
A smaller product gives \(m\le b_{p-1}<pi\), a larger one gives
\(m\ge a_{p+1}>pi+B_0\). All these separations hold uniformly since
\[
        pL\le J/50,\qquad pH+B_0=O(K^2)=o(J),\qquad J\ge N .
\]
In particular \(pi+B_0\le pJ+J/8\). Primality forces \(u=p,\ell=1\).
The extra terms of \eqref{trialseries} can likewise occur only with
multiplier \(p\).

Now multiply \(S\) by \(2^{pi-1}\). Earlier positions give an integer.
At \(pi\), \(G(i)=0\) and \(4^{p-1}-1\) is odd, giving a half-integer.
How far can later positions move it?
The ordinary contributions in the inspected interval occur only every
\(p\) steps and cost at most \(1/[2(2^p-1)]\le1/6\).
The extra term at \(pk\), if present, costs less than
\(2^{-p-3}\le1/32\) since \(k-i\ge3\).
The remaining tail costs less than \(2^{4C+4-B_0}<1/32\) by the geometric
estimate in \eqref{carry}. These errors cannot bring a half-integer
within \(2^{-J/8}\) of zero, as \eqref{endpt} and \eqref{pmargin} require.

Thus distinct late failures have distinct records. There are at most
\(2C\,2^{2C}\) records. Including the two discarded candidates, the three
residue classes, the \(O(K^2)\) intervals and the bounded number of
stretches gives the claimed \(N^{o(1)}\) bound.
\end{proof}

\section{Few runs force agreement at almost all positions}\label{few}

We have used pairs of failed finite trials to bound the number of
eligible positions. We now compare the two full continuations \(A,B\).
Their sums agree exactly, so we can bound the carry at every position.
Both can still have long blocks of selected terms. We will show that
one cannot select a long block that the other omits.

Write \(e_A,e_B\) for the indicators of selection, including the changed
terms, and \(b_A,b_B\) for the indicators of changes. Set
\[
                         g=e_B-e_A,\qquad b=b_B-b_A .
\]
Both differences vanish below \(j\), and \(g(j)=0,\ b(j)=1\).
The continuations have equal sums, so
\begin{equation}\label{difference}
 0=\sum_i\big(g(i)w_i+b(i)\delta_i\big)
  =\sum_{m\ge1}F(m)2^{-m},\qquad
 F(m)=\sum_{hi=m}\big(g(i)+(4^{h-1}-1)b(i)\big).
\end{equation}
Here we sum over \(i\ge j\) and positive multipliers \(h\). The series
are absolutely convergent, with \(|F(m)|\le3\cdot4^{m/j}\) as in
\eqref{trialseries}. A difference in selection first appears at its own
index. A difference in changes appears only at multiples from the second
onwards.

\begin{lemma}\label{almost}
Under the assumption that every trial fails, for sufficiently large \(N\)
at most \(N^{1/6}\) positions through \(2T\) have \(g(i)\ne0\).
\end{lemma}

\begin{proof}
A run is a maximal interval of constant digits. The selection word of
\(A\) has at most \(N^{o(1)}\) runs from \(j\) through \(5T\).
Indeed, it has boundedly many full blocks, and outside them every
selected term in this range is eligible, so Lemma~\ref{choices} applies.

For \(B\), only the wait after its extra change at \(j\) needs a
separate argument. There the ordinary terms can be ineligible even
outside a full block. To control this wait, compare the two binary words
from \(j+1\) through \(2j\). Their values as integers differ by
\[
                  \left|\sum_{i=j+1}^{2j}g(i)2^{2j-i}\right|=O(1).
\]
In fact, in \eqref{difference} the terms with \(h\ge2\) cost in total
\(O(4^{-j})\) before rescaling, as does the tail of the first powers
past \(2j\). Adding one to a binary integer of fixed length changes its
run count by at most two, since only a terminal string of ones and
the preceding zero change. Subtraction works in reverse. Hence \(B\)
also has \(N^{o(1)}\) runs, and so does \(g\).

Suppose more than \(N^{1/6}\) positions through \(2T\) have \(g\ne0\).
There is a run \([l,r]\subseteq[j,2T]\) of constant sign \(+1\) or
\(-1\) with length at least \(N^{1/8}\). We will detect it at twice
its index. The reason is the strict inequality
\begin{equation}\label{third}
        \frac1{2^2-1}=\frac13>
        \sum_{h\ge3}\frac1{2^h-1},
        \qquad
        \sum_{h\ge3}\frac1{2^h-1}\le\frac87\sum_{h\ge3}2^{-h}=\frac27 .
\end{equation}
To obtain the weight \(1/3\) we want the next binary positions to
receive this sign at every second step. To bound all competing weights
by \(2/7\) we align their progressions at the same time.

Put \(P=5K+2\) and \(W=\lfloor N^{1/24}\rfloor\).
Choose \(y\in[2l,2r]\) divisible by \(P!\) and at distance more than
\(2W\) from every \(hi\), \(1\le h\le P\), for which \(i\) is a run
boundary of \(g\) or a change in either continuation in \([j,5T]\).
Include the two endpoints of each run and \(j,5T\) in the boundary list.
This is possible. There are \(N^{o(1)}\) forbidden centers, excluding
at most \(N^{1/24+o(1)}\) integers, whereas the interval contains
at least \(N^{1/8}/P!\) multiples of \(P!\) for large \(N\).

For \(1\le v\le W\), a contribution to \(F(y+v)\) has
\(h\le(y+W)/j\le P\), and \(h\mid y+v\) exactly when \(h\mid v\).
No change contributes, and \(g((y+v)/h)=g(y/h)\) whenever \(h\mid v\).
For \(y/h<j\) both digits are zero by our choice of boundaries.
Consequently
\[
            F(y+v)=\sum_{\substack{h\le P\\ h\mid v}}g(y/h).
\]
After multiplying \eqref{difference} by \(2^y\), all earlier terms
through \(y\) are integral. The tail past \(y+W\) has magnitude
\(O(4^{4K}2^{-W(1-2/j)})=o(1)\). Extending the last displayed divisor
sum to all \(v\ge1\) with weights \(2^{-v}\) costs at most \(P2^{-W}\).
Since \(\sum_{v\ge1,\,h\mid v}2^{-v}=1/(2^h-1)\), we have proved
\[
          \dist\left(\sum_{h=1}^{P}\frac{g(y/h)}{2^h-1},\Z\right)=o(1).
\]
But the first term is integral and the second is \(\pm1/3\).
By \eqref{third} the distance is at least \(1/21\). This contradiction
proves the lemma.
\end{proof}

\section{Tracing a difference back to a change}\label{trace}

Even one isolated difference in selection could cancel the contribution
from the change at \(j\) at a prime multiple \(pj\). We now locate those
differences. The key is
that a short group of binary terms, separated from its neighbors by
long gaps, must sum to zero on its own.

In \eqref{difference} call \(hi\) a \emph{source} if \(g(i)\ne0\) and
\(h\ge1\), or \(b(i)\ne0\) and \(h\ge2\). Keep the position even if
its contributions cancel. Through \(2T\) there are at most \(N^{1/4}\)
source positions for large \(N\). Indeed each index contributes at most
\(2K\) multiples, Lemma~\ref{almost} bounds the indices with \(g\ne0\),
and there are only boundedly many changes.
Group the ordered source positions through \(2T\) into clusters, starting
a new one when the gap exceeds \(N^{1/8}\). Each cluster has diameter
at most \(N^{3/8}\).

\begin{lemma}\label{locations}
Every cluster meeting \([j,2T-N^{1/2}]\) contributes zero to
\eqref{difference}. If \(g(m)\ne0\) and \(m\le2T-N^{1/2}\), then
there are \(u\in[j,2T]\) with \(b(u)\ne0\) and an integer \(\ell\ge2\)
such that
\begin{equation}\label{near}
                          |m-\ell u|<N^{2/3}.
\end{equation}
\end{lemma}

\begin{proof}
As in \eqref{carry}, the integers
\[
 c_y=\sum_{m\le y}2^{y-m}F(m)=-\sum_{v\ge1}2^{-v}F(y+v)
\]
have magnitude \(O(4^{2K})=N^{o(1)}\) through \(2T\).
At every empty position the carry doubles. Thus a gap of at least
\(N^{1/8}-1\) empty positions forces a zero carry throughout the gap,
including the position just before it. Each cluster under consideration
has this much room on the right, since \(N^{1/2}-N^{3/8}>N^{1/8}\)
for large \(N\). On the left we have a similar gap or no earlier sources.
Hence the carries immediately before and at the end of the cluster
are both zero. Subtracting the rescaled partial sums proves the first
assertion.

A cluster containing \(m\) with \(g(m)\ne0\) cannot consist of first
powers alone. In a finite signed binary sum with coefficients \(0,\pm1\),
the first nonzero term outweighs all later terms. Thus the cluster
contains \(hi\) with \(h\ge2\) and either \(b(i)\ne0\) or \(g(i)\ne0\).
If \(b(i)\ne0\) we have found a change. Otherwise repeat at \(i\).

For clarity, write \(m_0=m\) and denote the successive indices by \(m_r\).
Then
\[
       |m_{r-1}-h_r m_r|\le N^{3/8},\qquad h_r\ge2,\qquad m_r\ge j.
\]
Each step reduces the index by a factor of at least \(3/2\) for large
\(N\), so the descent stays in range and ends at some \(m_q=u\)
with \(b(u)\ne0\) in \(q=O(\log(2K))\) steps. The errors do not grow
too much on reversing the descent. Indeed
\[
 \ell=\prod_{r=1}^q h_r
 \le\prod_{r=1}^q\frac{m_{r-1}}{m_r}
            \left(1+\frac{N^{3/8}}j\right)^q
 =\frac{m}{u}\left(1+\frac{N^{3/8}}j\right)^q\le3K .
\]
Thus \(|m-\ell u|\le q\ell N^{3/8}<N^{2/3}\), as claimed.
\end{proof}

\section{A prime multiple inside a full block}\label{lastprime}

\begin{proof}[Completion of the proof of Lemma~\ref{advancelemma}]
Recall that \(A\) and \(B\) first differ at \(j\), and one of them
selects the whole block \([T,2T-2]\).
We will examine \(pj\) for a prime \(p\) chosen well inside this block.
Two kinds of interference are possible. A first power could occur at
\(pj\) itself. A higher power could come from a difference in selection
much earlier. The full block rules out the first possibility once we
show the other continuation is full nearby. Primality will rule out
the second, since Lemma~\ref{locations} would trace such a higher
power to a \emph{composite} multiple of a change.

Choose \(R\ge6\) so large that for every real \(\lambda\ge2^{R-2}\)
the interval \((5\lambda/4,7\lambda/4)\) contains more than \(2R+12\)
primes. This is possible by the prime number theorem \cite[p.~705]{PNT},
since the count is asymptotic to \(\lambda/(2\log\lambda)\).
Take \(\lambda=T/j\), which lies between \(2^{R-2}\) and \(K\)
by \eqref{range} and \(N\le j<2N\).

We can choose one of these primes so that, for each change \(u\) of
either continuation in \([j,5T]\),
\begin{equation}\label{avoid}
      |pj-hu|>N^{3/4}\qquad(h\ge1\text{ an integer},\ h\ne p).
\end{equation}
Indeed, a violation requires \(h<p\) since \(u\ge j>N^{3/4}\).
Two distinct primes excluded by the same \(u\) would give
\[
          |ph'-p'h|j\le(h+h')N^{3/4}<j
\]
because \(p,p'<2K\). The fractions \(p/h\) and \(p'/h'\) would be
equal despite having distinct prime numerators in lowest terms.
Thus each change excludes at most one prime, and the two continuations
together have at most \(2(R+3)+1\) changes in range.

Consider the interval of radius \(N^{1/2}\) around \(pj\).
It is contained in \([T,2T-2]\) and lies beyond \(2j\).
The other continuation has no standard block boundary in this interval.
Indeed, a block starting at \(u\) ends at \(2u-2\), and \eqref{avoid}
with \(h=1,2\) keeps both ends away. The initial block has already ended.
If the other continuation were between blocks throughout the interval,
it would select at most \(N^{o(1)}\) positions there by Lemma~\ref{choices},
since all would be eligible. This would give more than \(N^{1/6}\)
disagreements, contradicting Lemma~\ref{almost}. Thus both continuations
are full there and \(g\) vanishes throughout the interval.

The cluster containing \(pj\) exists because \(b(j)=1\).
Its diameter is at most \(N^{3/8}\), so there are no first powers in it.
If it contained \(hi\) with \(h\ge2\) and \(g(i)\ne0\), we could apply
\eqref{near} to \(i\), obtaining
\[
             |pj-h\ell u|\le N^{3/8}+2K N^{2/3}<N^{3/4}.
\]
This violates \eqref{avoid} because \(h\ell\) is composite.
Hence only changes contribute to the cluster, and \eqref{avoid} forces
their multiplier to be \(p\). The entire contribution is
\[
          (4^{p-1}-1)\sum_{u:\,pu\ \text{in the cluster}} b(u)2^{-pu}.
\]
It is nonzero. The term at \(u=j\) dominates all later terms and
\(b(u)=0\) for \(u<j\). This contradicts Lemma~\ref{locations}, since
\(pj<7T/4<2T-N^{1/2}\). The assumption that all trials fail is therefore
impossible. The bound \(R+6\) on the number of changes suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\ref{upper}]
Use ordinary steps and standard blocks until the failure index is large
enough to apply Lemma~\ref{advancelemma}. At each subsequent failure use
that lemma and resume ordinary decisions from the ready prefix.
All changes obey the required spacing. At the end of each stage the
remainder is positive and bounded by the ordinary tail, which tends to
zero. This proves equality to the target and infinite support, including
when the last stage continues ordinarily forever.

If the lemma is used at successive failure indices \(n_k,n_{k+1}\), then
\[
 n_{k+1}>2n_k\left\lfloor\sqrt{\log(2n_k)}\right\rfloor .
\]
Thus \(\log n_k\) grows at least linearly in \(k\), and
\(\log n_{k+1}-\log n_k\ge\tfrac12\log k-O(1)\).
Summing gives \(\log n_k\ge\tfrac12 k\log k-O(k)\).
There are \(O(\log X/\log\log X)\) stages starting through \(X\).
Counting the full cost of a stage even if it ends past \(X\) gives
the same bound for \(M(X)\). The initial cost, the cost per stage and
every threshold are independent of the target.
\end{proof}

\section{Restoring the ordinary denominators}\label{restore}

Suppose the target \(x\) is rational and the only shifts are 1 and 4.
Keep the selected exponents and restore every denominator to \(2^n-1\).
With finitely many changes this subtracts a rational number.
With infinitely many changes, either bound in
Theorem~\ref{main}\ref{upper} suffices to make the restored sum irrational.
We write \(\delta_s=\delta_s(4)\) for the amount lost at each change.

\subsection{Spacing alone}

\begin{proposition}\label{prop:correction}
Let \(3\le s_1<s_2<\cdots\) be integers with \(s_{k+1}\ge2s_k-2\).
Then \(\sum_{k\ge1}\delta_{s_k}\) is irrational.
\end{proposition}

\begin{proof}
The closer the changes, the larger the tail we have to control.
At the closest permitted spacing, two successive denominators
share a large factor. We exploit that saving by taking a least
common multiple. Write
\[
 A(s)=(2^{s-2}-1)(2^s-1),\qquad
 \delta_s=\frac{3}{4A(s)},\qquad
 D_k=4\operatorname{lcm}\big(A(s_1),\ldots,A(s_k)\big).
\]
The positive tail after \(k\) terms is \(O(4^{-s_{k+1}})=O(4^{-2s_k})\)
by the spacing. It suffices to show that \(Z_k=D_k4^{-2s_k}\) tends
to zero. Indeed, if the sum had denominator \(q\), multiplying the tail by
\(qD_k\) would give a positive integer tending to zero.

Put \(s=s_k\), \(t=s_{k+1}\) and \(G=\gcd(A(t),D_k/4)\).
Only the factor \(A(t)/G\) is new in the least common multiple.
Since \(A(t)<4^{t-1}\),
\[
 \frac{Z_{k+1}}{Z_k}=\frac{A(t)}G\,4^{2s-2t}
                   <\frac{4^{2s-1-t}}G.
\]
If \(t\ge2s\), the ratio is below \(1/4\). If \(t=2s-2\), then
\(t-2=2(s-2)\), so \(2^{s-2}-1\) divides both \(A(s)\) and \(A(t)\).
The ratio is then below \(4/(2^{s-2}-1)\), eventually less than \(1/2\).
At \(t=2s-1\) the ratio is below \(1/G\le1\).
Thus \(Z_k\to0\) unless every sufficiently late step has \(t=2s-1\).

In that remaining case choose an odd term \(m=s_r\) after the rule
has become permanent. For every positive multiple \(v\) of the
multiplicative order of 2 modulo \(m\),
\[
                 s_{r+v}=1+2^v(m-1)\equiv0\pmod m .
\]
Hence \(2^m-1\) divides both \(A(m)\) and \(A(s_{r+v})\).
At each of these infinitely many steps the ratio is below
\(1/(2^m-1)\), which again gives \(Z_k\to0\).
\end{proof}

\subsection{A sublogarithmic count alone}

\begin{corollary}\label{liouville}
Suppose a rational target has an expansion with shifts 1 and 4 and
\(M(X)=o(\log X)\). With no restriction on the spacing, the restored
sum is rational if there are finitely many changes and is a Liouville
number otherwise.
\end{corollary}

\begin{proof}
Only the infinite case needs proof. List the changes as
\(a_1<a_2<\cdots\) and put \(S_k=a_1+\cdots+a_k\).
A large jump past \(a_k\) may follow a cluster of changes.
To control the product of their denominators we compare \(a_{k+1}\) with \(S_k\).
In fact
\[
                 \limsup_{k\to\infty}\frac{a_{k+1}}{S_k}=\infty.
\]
Otherwise \(S_{k+1}\le(1+C)S_k\) eventually for some constant \(C\),
giving \(\log a_k\le\log S_k=O(k)\). This contradicts
\(k=M(a_k)=o(\log a_k)\).

Write \(L\) for the restored sum and \(D\) for the denominator of \(x\).
The reduced fractions
\[
 \frac{p_k}{q_k}=x-\sum_{r\le k}\delta_{a_r}
 \quad\text{satisfy}\quad
 q_k\le D\,4^{S_k},\qquad
 0<\frac{p_k}{q_k}-L=O(4^{-a_{k+1}}).
\]
The first bound uses the product of the correction denominators.
The second follows by summing \(O(4^{-j})\) over every \(j\ge a_{k+1}\).
The denominators tend to infinity since the fractions strictly decrease
and are bounded. Along a subsequence with \(a_{k+1}/S_k\to\infty\),
the positive error is eventually less than \(q_k^{-d}\) for each fixed
\(d>0\). This excludes a rational limit and proves the Liouville property.
\end{proof}

For \(1/2\), restoring the ordinary denominators in
Theorem~\ref{main}\ref{upper} therefore gives a counterexample to
problem~257 exactly when the changes stop. More generally, a counterexample
exists if and only if some rational \(x\in(0,1/8]\) has an infinite
expansion with shifts 1 and 4 and only finitely many changes.
Indeed, finitely many changes preserve rationality, and any infinite
ordinary subseries with rational sum has arbitrarily small positive
rational tails. Whether such a target exists remains open.

\section*{Verification}

A separate AI reviewer checked the mathematics and exposition of the
16-page draft of 14 December 2026 and proposed the extensions in
Theorem~\ref{sizes}\ref{intshifts}, Proposition~\ref{prop:correction}
and Corollary~\ref{liouville}. That audit covered the earlier statements and proofs.

The proofs require no computation. To reproduce the finite checks,
run both commands from the root of the extracted verification archive.
\begin{verbatim}
python3 -I checks/check_shifts.py
python3 -I checks/check_spacing.py
\end{verbatim}
The first program checks the decision boundaries, shift costs and
blocks in Sections~\ref{sec:algorithm}--\ref{sec:three}, both endpoints
of the seven-block example in Section~\ref{sec:forcing} and the
denominator estimates in Section~\ref{restore}. As a check on the
implementation, it reproduces the first 256 decisions for \(1/2\)
without a change.

The second program checks the forcing inequalities for \(5\le s\le64\).
For Lemma~\ref{backup} it checks 4,070 pairs \((N,t)\), certifying
the ordinary decisions through \(2t-4\) on the entire interval of
possible errors \(0\le d<\Delta_t\) for each pair. It also tests
the prime comparisons, signed carries and aligned sums in
Sections~\ref{records}--\ref{lastprime} by exact arithmetic.

\end{document}